\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{pine}{HTML}{006453}
\definecolor{ink}{HTML}{122F35}
\usepackage[colorlinks=true,allcolors=pine,pdfencoding=auto,
 pdftitle={Prescribing element frequencies in union-closed extensions},
 pdfauthor={Shenhao Huang},pdfsubject={Research draft, version 1. Primarily AI-generated, without independent human peer review.},
 pdfkeywords={Frankl-completeness, union-closed sets, element frequencies, integer biases, Lean 4}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\rev}{782435c10c801c827ce650c4c2587f2c34072637f697d10e9ea1824675dbd7e7}
\newcommand{\src}[2]{\href{https://github.com/shenhuang343/frankl/blob/\rev/#1}{#2}}
\newcommand{\tree}{\href{https://github.com/shenhuang343/frankl/tree/\rev}{source tree}}

\newcommand{\sid}[1]{\src{formal/Frankl/#1.lean}{\texttt{#1}}}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\small\bfseries\color{pine} EXTREMAL SET THEORY \quad / \quad RESEARCH PREPRINT \quad / \quad v1}
\par\medskip
\noindent{\color{ink}\LARGE\bfseries Prescribing element frequencies\\[3pt]in union-closed extensions}\par\medskip
\noindent\href{https://orcid.org/0009-0009-0442-9959}{\textbf{Shenhao Huang}}
\hfill 30 December 2026\par
\noindent{\small Southwest Petroleum University \enspace $\cdot$ \enspace
\href{https://orcid.org/0009-0009-0442-9959}{ORCID 0009-0009-0442-9959}}\par\medskip
\hrule\smallskip
\newcommand{\ep}{\varnothing}
\newcommand{\one}{\mathbf 1}
\newcommand{\M}{\mathcal M}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cC}{\mathcal C}
\begin{abstract}
Fix the members of a union-closed family that lie entirely in a marked set.
For each mark take the number of members containing it minus the number omitting it.
We prove that failure of Frankl-completeness is equivalent to realizing
every integer vector of these differences with common parity. If all
marks can stay at or below half, they can all tie simultaneously. We
characterize this case by deletion of short rows and one test of
Frankl-completeness. We also determine all positive integers by which
one can multiply every target satisfying the short-row inequalities
to make it realizable. For the unions of at least two disjoint pairs, the smallest
positive difference on one endpoint, with every other mark tied,
requires exactly nine times as many rows as the prescribed family.
\end{abstract}
\noindent{\small\textbf{Status.} Primarily AI-generated by OpenAI Codex.
The author's understanding of the arguments is partial.
There has been no independent human peer review.}

\section{The realization problem}
Let $V$ be a set of $n\ge1$ marked elements and $P\subseteq 2^V$
a family closed under pairwise unions. All sets and families are finite. Members of
a family are distinct and will be called rows. We allow new elements.
An \emph{exact extension} is a union-closed family $H$ with
$H\cap 2^V=P$. Write
\[
 r_i(H)=|\{X\in H:i\in X\}|,\qquad b_i(H)=2r_i(H)-|H| \quad(i\in V).
\]
The \emph{bias} vector $b(H)$ has common parity since
$b_i(H)\equiv |H|\pmod 2$. Call $z$ \emph{attainable} if some exact
extension has bias $z$. The number of rows may depend on $z$. We write $e_i$ for
the $i$th unit vector, $\one$ for the all-ones vector, and $\one_A$ for
an indicator. A mark ties if $b_i=0$.

Ordinary \emph{Frankl-completeness} (FC) on $V$ means that every
union-closed family containing $P$ has $b_i\ge0$ for some $i\in V$.
This quantifies even over extensions with additional internal rows.
On the empty marked set no family is FC.

\begin{theorem}\label{thm:nonfc}
The following are equivalent.
\begin{enumerate}
\item $P$ fails FC on $V$.
\item Every $z\in\Z^V$ of common parity is attainable.
\item $-\one$ is attainable, so each mark occurs in exactly $(|H|-1)/2$ rows.
\end{enumerate}
In the last assertion one can use at most $n^2+1$ elements in total
for $n\ge13$, and at most $n^2+6$ for $1\le n\le12$.
\end{theorem}

\noindent New elements can occur in more than half the rows.
Frankl's conjecture asks whether every finite union-closed family with a
nonempty row has some element in at least half its rows~\cite{survey}.
It remains open.

\subsection{Strict majorities and simultaneous ties}
Call singletons and two-element rows of $P$ \emph{short}.
Put $S=\{i:\{i\}\in P\}$, let $L$ be the union of the short rows,
and write $W=V\setminus L$, $P_0=P\cap 2^W$.
Call $P$ \emph{eligible} if some exact extension satisfies $b_i\le0$
for all $i\in V$.

\begin{theorem}\label{thm:eligible}
Eligibility, attainability of the zero vector, and the conjunction of
the following two conditions are equivalent.
\begin{enumerate}
\item $X\setminus R\in P$ for every $X\in P$ and every short row $R$.
\item $P_0$ fails FC on $W$.
\end{enumerate}
When these hold, one can also tie all of $L$ and keep all of $W$
strictly below half, using at most $n^2+3$ new elements.
\end{theorem}

Thus in the absence of short rows, FC forces a strict majority in
every exact extension. The exactness assumption matters since
$2^V$ itself ties every mark.

Under the deletion condition, $L$ splits into singleton blocks on
$S$ and disjoint pairs on $L\setminus S$. Indeed, deleting a singleton
from a two-element row yields the other singleton. Two remaining
pairs with a common endpoint would likewise yield a singleton.
Write $s=|S|$, $p=(|L|-s)/2$, $t=|W|$ and $k=2^s$.
An integer target $z$ is \emph{admissible} if
\begin{equation}\label{eq:admissible}
 z_i\ge0\ \ (\{i\}\in P),\qquad z_i+z_j\ge0\ \ (\{i,j\}\in P,\ i\ne j).
\end{equation}
Call it \emph{neutral} when all these inequalities are equalities.

\begin{theorem}\label{thm:neutral}
For eligible $P$, a neutral $z$ is attainable precisely when
\begin{equation}\label{eq:grid}
 k\mid z_i\quad(i\notin S),\qquad
 z_i/k\equiv z_j/k\pmod2\quad(i,j\notin S).
\end{equation}
Such vectors can be added to the bias of any exact extension.
\end{theorem}

\subsection{Universal multipliers}
A positive integer $M$ is \emph{universal} for $P$ if $Mz$ is
attainable for every admissible integer vector $z$. Define
\[
 G_r=\left\{\sum_{j=0}^{r}c_j2^{r-j}3^j:c_j\in\Z_{\ge0}\right\},
 \qquad r=\max(p-2,0).
\]
\begin{theorem}\label{thm:univ}
A universal multiplier exists exactly for eligible $P$.
For these families the complete list is given by the middle column.
\begin{center}
\begin{tabular}{lll}
\toprule
Blocks & Condition & Least positive $M$\\
\midrule
$p\ge1$       & $M\in 2kG_r$ & $2^{s+1+r}$\\
$p=0,\ t\ge2$ & $2k\mid M$ & $2^{s+1}$\\
$p=0,\ t=1$ & $k\mid M$ & $2^s$\\
$p=t=0$ & $2^{s-1}\mid M$ & $2^{s-1}$\\
\bottomrule
\end{tabular}
\end{center}
For fixed $n$, exactly the multiples of $2^{n-1}$ work for all
eligible families.
\end{theorem}

For the unions of four disjoint pairs this gives the nonnegative
combinations of $8,12,18$, excluding zero. The value $22$ fails
but every even integer from $24$ onward works. This classification
concerns all admissible targets simultaneously. For an individual
target, a smaller multiplier may suffice.

\begin{theorem}\label{thm:nine}
Suppose $V$ is partitioned into $s$ singletons and $p\ge2$ pairs
and $P$ consists of all unions of blocks, including $\ep$.
For an endpoint $i$ of a pair, the least positive $M$ with $Me_i$
attainable is $2^{s+p-1}$. At this value the minimum number of rows
is $9|P|$, and the minimum number of new elements is two. Both
minima can be attained together. Table~\ref{tab:sharp} describes
all extensions attaining the row minimum.
\end{theorem}

\paragraph{Background.}
Poonen's criterion~\cite{poonen,errata} uses nonnegative weights of sum one
that give a nonnegative weighted bias on every stable test.
Pulaj~\cite{pulaj} studies the corresponding cutting planes.
The flow criterion~\cite{flow} reduces the tests to directed cuts
on faces of the cube. We will use two consequences of this reduction
and retain a positive contribution from minimal rows in its proof.
Our arithmetic arguments use exact sums of test biases. A union of
families could lose summands through repeated rows, so the first
step is to give those summands separate outside traces.

\section{Stable tests and non-completeness}
A \emph{stable test} is a union-closed $B\subseteq2^V$ such that
$X\cup Y\in B$ whenever $X\in B$ and $Y\in P$. Write $\M$ for the
additive monoid generated by all $b(B)$, with the empty sum allowed.

\begin{lemma}\label{lem:sum}
The attainable biases are exactly $b(P)+\M$. If a sum in $\M$
uses $h$ types of tests with each multiplicity at most $2^\ell$,
it can be added to $b(P)$ using $\ell+a$ new elements whenever
$\binom{a}{u}\ge h$ for some $1\le u\le a$.
\end{lemma}
\begin{proof}
Group rows $X$ by their outside trace $X\setminus V$. The marked parts of each
group form a stable test and their biases add. The empty trace
contributes $b(P)$.

Conversely keep $P$ and take disjoint sets of $\ell$ and $a$ new
elements. Assign each type a different $u$-element subset of the
second set as its label. For multiplicity $c$ choose the last $c$
subsets of the first set in binary order. Take every union of a
test row, one chosen subset and its label. At every label of size
greater than $u$ include all subsets of the remaining $n+\ell$
elements. The latter rows contribute zero bias on $V$.
Within a type the chosen subsets are closed under union since taking
a union cannot decrease the binary value. Distinct labels of size
$u$ unite to a larger label. Stability handles unions with $P$.
All added rows have a nonempty label.
\end{proof}

\begin{proof}[Proof of the equivalences in Theorem~\ref{thm:nonfc}]
Suppose $P$ fails FC. Decomposing any witnessing family, including
its entire internal part as one stable test, gives $y\in\M$ with
$y_i<0$ for all $i$. Put $K=2^{n-1}$. The family of all subsets
containing $i$ is stable with bias $Ke_i$. Thus $Kz\in\M$ for
every $z\in\Z^V$. Indeed, choose a nonnegative integer $a$ with
$ay\le z$, then add the required multiples of $Ke_i$ to $Kay$.
For any $x\in\M$ we now have
\[
 -x=(K-1)x+K(-x)\in\M,
\]
so $\M$ is a group.

No singleton belongs to $P$, since adding it would inject missing
rows into present rows in every extension. Consequently the cube
with $\{i\}$ deleted is stable, as a union equal to $\{i\}$ must use
that singleton. Its bias is $\one-2e_i$. The cube with $\ep$
deleted is stable with bias $\one$. Taking differences gives $2e_i$
for every $i$. Together with $\one$ these generate all common-parity
vectors, including $b(P)$. Lemma~\ref{lem:sum} gives the assertion.
The target $-\one$ has common parity and any realization witnesses
failure of FC.
\end{proof}

\subsection{How many new elements suffice?}
We give an explicit bound for all targets. We use the following
consequence of \cite[Theorems 1 and 2]{flow}. When $P$ fails FC
there are stable tests $T_i\supseteq P$ containing $2^{V\setminus\{i\}}$
and a common vector $q>0$ with $q\cdot b(T_i)<0$ for every $i$.

\begin{lemma}\label{lem:drop}
Put $R=K^{n-1}=2^{(n-1)^2}$. For any positive integer $m$ with
$m^2\ge n$ there are integers $D,c_i$ satisfying
\[
 1\le D\le R,\qquad 0\le Kc_i\le mR,\qquad
 \sum_i c_i b(T_i)=-D\one.
\]
\end{lemma}
\begin{proof}
Set $B_{ij}=-b_j(T_i)$. Every off-diagonal entry is nonpositive
since $T_i$ contains $\{j\}$ for $j\ne i$, and $Bq>0$.
If $Bx\ge0$ and $\lambda=\min_i x_i/q_i<0$, take a minimizing $i$.
Then $(Bx)_i\le\lambda(Bq)_i<0$, a contradiction. Thus $B$ is
invertible by applying this to both signs of a kernel vector,
and $B^{-1}$ is entrywise nonnegative.

Let $B_i$ replace row $i$ by $\one^\top$. The determinants of
$B,B_i$ are divisible by $K$ since subtracting their first column
from every other column leaves those columns even. Cramer's rule
for $B^\top x=\one$ and $x\ge0$ give the claimed identity with
$D=|\det B|/K$, $c_i=|\det B_i|/K$.

Under uniform measure on the cube, the sign functions
$f_j(X)=2\,\one_{j\in X}-1$ are orthonormal. Their inner products
with $2\,\one_{T_i}-1$ are $b_j(T_i)/K$. Bessel's inequality gives
norm at most $K$ for each row of $B$. Hadamard's determinant
bound gives $|\det B|\le K^n$ and $|\det B_i|\le mK^{n-1}$.
\end{proof}

\begin{proposition}\label{prop:budget}
If $P$ fails FC and $z$ has common parity with $|z_i|\le aK$,
it suffices to add $(n-1)^2+\ell+h$ elements, for any nonnegative
integers $a,\ell,h$ and positive integers $m,u$ satisfying
\[
 m^2\ge n,\qquad 2^\ell\ge n(a+1)m,\qquad
 1\le u\le h,\qquad \binom hu\ge2n+1.
\]
The same bound holds for $z=-\one$ with $a=0$.
\end{proposition}
\begin{proof}
Write $z_i=w-2u_i$ with $w=aK$ or $aK-1$ according to parity,
so $0\le u_i\le aK$. For the special target take $w=-1$, $u_i=0$.
Along with $P$, take $p_i=r_i(P)+u_i$ copies of the cube
missing $\{i\}$. Their combined bias at $j$ is
$\sum_i p_i-|P|-2u_j$, leaving a constant correction
$U=w+|P|-\sum_i p_i$.

Put $E=n(a+1)K$. We have $|U|\le E$. Indeed $\sum_i p_i\le E$
and $w+|P|\le(a+2)K\le E$ for $n\ge2$. For $n=1$, $|P|\le1$
by the absence of singletons. If $w+|P|<0$, then $P$ is empty
and $\sum_i p_i\le naK$.

Take the least nonnegative integer $f$ with $v=U+fD\ge0$.
Then $f\le E$ and $v\le\max(E,D)$. Add $fc_i$ copies of $T_i$
and $v$ copies of the cube missing $\ep$. Lemma~\ref{lem:drop}
gives exactly the correction $U\one$. Since $K\le R$, each
multiplicity is at most $n(a+1)mR\le 2^{\ell+(n-1)^2}$.
Apply Lemma~\ref{lem:sum} to the $2n+1$ types.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:nonfc}]
For $n\ge13$, take $j=\lfloor(n-13)/2\rfloor$ and
$(m,\ell,h,u)=(4+j,6+j,7+j,3)$. At $n=14+2j$ the required
inequalities hold since
\[
 14+2j\le(4+j)^2,\quad (14+2j)(4+j)\le 2^{6+j},\quad
 29+4j\le\binom{7+j}3.
\]
The product grows by a factor at most two and the binomial by at
least 21 at each step, starting at $j=0$. Now $\ell+h\le n$.
For $1\le n\le12$ take $m=\lceil\sqrt n\rceil$,
$\ell=\lceil\log_2(nm)\rceil$, and the least $h$ allowing
$u=\lceil h/2\rceil$. The resulting total bounds in order are
$4,9,15,21,31,42,54,68,84,104,124,146$, each at most $n^2+6$.
\end{proof}

\section{When an exact extension forces a strict majority}
\subsection{The contribution of minimal rows}
We need to turn ordinary FC into a strict inequality in the absence
of short internal rows. For each $i$ consider the event
\[
 E_i=\{y\subseteq V\setminus\{i\}:y\cap X\ne\ep
                  \text{ whenever }X\in P,\ i\in X\}.
\]
On the cube of subsets of $V\setminus\{i\}$, direct each edge
upward and give edges adding $j$ capacity $q_j$. Write $c_q(D)$
for the total capacity of edges entering $D$ from outside it.
If $P$ is FC, \cite[Theorems 1 and 2]{flow} gives $q\ge0$ of
sum one with the following properties.
\begin{equation}\label{eq:cut}
 q\cdot b(B)\ge0\quad\text{for every stable test }B,\qquad
 c_q(D)\ge q_i |D|\quad\text{for every }D\subseteq E_i.
\end{equation}
The second inequality follows by summing the required net inflows.
Write $q(X)=\sum_{j\in X}q_j$. An \emph{atom} is a nonempty row
minimal under inclusion among nonempty rows.

\begin{lemma}\label{lem:atoms}
For $q$ as in~\eqref{eq:cut}, any exact extension satisfies
\begin{equation}\label{eq:atom}
 q\cdot b(H)\ \ge\
 \sum_{\substack{R\text{ atom of }P\\ |R|\ge3}}
 \left(1-\frac{2|R|-1}{2^{|R|}-1}\right)q(R).
\end{equation}
If every atom has size at least $a\ge3$, the right side is at least
$(2a/7)\max_i q_i$.
\end{lemma}
\begin{proof}
All nonempty outside traces contribute nonnegatively by~\eqref{eq:cut}.
It suffices to bound the score of $B=P\cup\{\ep\}$ because adding
$\ep$ can only reduce the score. We give the generator argument
of~\cite[Lemma 7]{ag}, \cite[Lemmas 3 and 4]{long} in its weighted
form~\cite[Section 3]{flow}, keeping the terms from the atoms.

Take complements of $B$ in $V$ to obtain an intersection-closed
family $\cC$ containing $V$. For $y\subseteq V$ let $x(y)$ be the
least member of $\cC$ containing $y$. Put
\[
 G_X=\{y:x(y)=X\},\quad J_X=|G_X|,\quad v(y)=1/J_{x(y)} .
\]
Each class has mass one. If $X\subseteq Z$ in $\cC$, adjoining
$Z\setminus X$ injects $G_X$ into $G_Z$, so $v$ is decreasing.
The largest row of $B$ disjoint from $y$ is $V\setminus x(y)$.
Hence $y\in E_i$ exactly when $i\in x(y)\setminus y$.

For $j\ne i$ let $a_{ji}$ sum $v$ at the destinations of the edges
entering $E_i$ in direction $j$, and put $a_{ii}=0$.
Apply~\eqref{eq:cut} to $\{y\in E_i:v(y)\ge t\}$ and integrate
over $t>0$. An edge within $E_i$ never enters a level set by
monotonicity. Thus
\[
 q_i\sum_{y\in E_i} v(y)\le\sum_j q_j a_{ji}.
\]
Write $\Delta_j=\sum_{y:j\notin y}(v(y)-v(y\cup\{j\}))$.
The class masses give $b_j(B)=\sum_y(1-2\,\one_{j\in x(y)})v(y)$.
Pairing by $j$ gives
\[
 b_j(B)=\Delta_j-2\sum_{y\in E_j}v(y),\qquad
 q\cdot b(B)\ge\sum_j q_j\left(\Delta_j-2\sum_i a_{ji}\right).
\]

Fix $j$. Edges staying in one class contribute zero. Group the others
by source class $X$ and destination class $Z$. Here $j\notin X$,
$Z=x(X\cup\{j\})$, and every generator of $X$ gives one edge
to $Z$. Put $h=|Z\setminus(X\cup\{j\})|$, $u=J_X/J_Z$.
The group contributes $1-u$ to $\Delta_j$ and $hu$ to the entry sum,
since the new indices entered are precisely those $h$ elements.
The net contribution is therefore
\begin{equation}\label{eq:group}
 1-(2h+1)u .
\end{equation}
Adding any subset of the $h$ extra elements at the upper endpoint
still gives a generator of $Z$. Intersecting with $X$ recovers the
starting generator, so $2^h u\le1$.

If $Z\setminus\{j\}\notin\cC$, adding all $h$ extra elements alone
to a starting generator also gives a generator of $Z$, since the
closure contains $Z\setminus\{j\}$ and lies in $Z$. These generators
omit $j$, so $(2^h+1)u\le1$. Thus~\eqref{eq:group} is nonnegative
as $2^h\ge2h$. If $Z\setminus\{j\}\in\cC$, sum over all groups
ending at $Z$. Their upper endpoints are disjoint, giving $\sum u\le1$.
One group starts at $Z\setminus\{j\}$ with $h=0$. Each other group
has $2hu\le1$, so the total is again nonnegative.

Now take an atom $R$ of size $r\ge3$ and $j\in R$. For the destination
$V$, every group is individually nonnegative since $\{j\}\notin B$.
Put $X=V\setminus R$. For each $y\in G_X$ and every nonempty
$D\subseteq R$, the closure of $y\cup D$ is $V$. Its complement
is a row contained in $R$ and disjoint from $D$, hence empty.
Splitting along $R$ recovers $y,D$, giving $J_V\ge(2^r-1)J_X$.
Taking $D=\{j\}$ gives a group $X\to V$ with $h=r-1$.
Distinct atoms give distinct source classes even when they overlap.
Summing their contributions in~\eqref{eq:group} proves~\eqref{eq:atom}.

Finally choose a least-weight element from each atom and let $D$
be the set of choices. It meets every nonempty row of $P$.
For $i\notin D$ the event of containing $D$ in the cube missing $i$
lies in $E_i$. Its entering capacity is its size times $q(D)$,
so $q(D)\ge q_i$. This holds also for $i\in D$. Thus
$\sum_R q(R)\ge a q(D)\ge a\max_i q_i$, and the coefficient
in~\eqref{eq:atom} is at least $2/7$ for $r\ge3$.
\end{proof}

\subsection{The deletion test and its converse}
Adding a singleton injects rows missing its element into rows
containing it. For a pair $ij=\{i,j\}$, call the four states
$00,10,01,11$ in the order $i,j$. If $ij$ is internal, adding it
injects the $00$ rows into the $11$ rows and
\begin{equation}\label{eq:pair}
 b_i+b_j=2(\#11-\#00).
\end{equation}
This proves~\eqref{eq:admissible} for every attainable vector.
Equality makes the injection bijective, allowing deletion of the
whole pair from any row. From a split row first add the pair, then
apply the inverse. We call the freedom to add and delete a whole
block \emph{toggling} that block.

If every mark is at most half, all short rows are at equality.
Consequently marks in $L$ tie and the internal rows allow every
short deletion. Restrict the set of marks to $W$, retaining all
rows of $H$. The new internal family is exactly $P_0$ and it has
no short rows. If it were FC, Lemma~\ref{lem:atoms} would give a
positive score, impossible. This proves necessity in
Theorem~\ref{thm:eligible}.

Conversely assume the two conditions there. Repeated deletion gives
$X\setminus L\in P_0$ for every $X\in P$. Each $X\in P$ contained
in $L$ is a union of blocks, since a split pair would leave a singleton
after deleting all other blocks. Define $g$ to fix the singleton
blocks and exchange the two endpoints of each pair. Addition and
deletion in $P$ give
\begin{equation}\label{eq:mate}
 r_i(P)+r_{g(i)}(P)=|P|,\qquad
 b_i(P)=r_i(P)-r_{g(i)}(P)\quad(i\in L).
\end{equation}
If $W=\ep$ then no pair splits in $P$, so $P$ already ties every mark.

Suppose now $t=|W|>0$. Write $m=|L|$, $D=2^{\max(m-2,0)}$.
For each $i\in L$ put
\[
 B_i=2^V\setminus\{X\subseteq L:i\in X,\ g(i)\notin X\}.
\]
This union-closed family contains $P$. For a pair it deletes $D$
rows, balanced on all other marks of $L$. For a singleton it deletes
none. Thus $b(B_i)|_L=D(e_{g(i)}-e_i)$ and by~\eqref{eq:mate}
\[
 v=D b(P)+\sum_{i\in L}r_i(P)b(B_i)
 \quad\text{vanishes on }L.
\]
On $W$ each entry is at most $(m+1)2^n2^m<A2^m$ with
$A=2^{n+m+1}$, using $m+1\le2^m$.

Apply Lemma~\ref{lem:drop} to $P_0$ on $W$ with its parameter
$m$ chosen as $t$. This gives tests $T_j\supseteq P_0$ with
multiplicities $c_j\le 2^{(t-1)^2}$, since $t\le2^{t-1}$,
whose combined bias is strictly negative on $W$. Lift each to
$T_j^+=\{X\cup Y:X\in T_j,\ Y\subseteq L\}$. These tests contain
$P$, vanish in bias on $L$ and multiply biases on $W$ by $2^m$.
Thus
\[
 v+\sum_{j\in W} A c_j b(T_j^+)
\]
has the required signs. Retain one copy of $P$ as the internal
family. The remaining $n+1$ types have multiplicities at most
$2^{n+m+1+(t-1)^2}$. Taking singleton labels in Lemma~\ref{lem:sum}
uses at most $2n+m+2+(t-1)^2\le n^2+3$ new elements, since the
difference is $m(m+2t-3)\ge0$. This proves the bounded assertion.
It remains to show that all deficits can be removed simultaneously.

\paragraph{An asymmetric pair.}
On $V=\{1,2,3,4,5\}$ take $P=\{\ep,12,345,1345,12345\}$,
writing strings for sets. The biases on $1,2$ are $1,-1$.
Use four tests, the cube missing $\{1\}$ and, for each $i=3,4,5$,
the rows either missing $i$ or containing $345$. The latter three
tests have combined bias $(0,0,-4,-4,-4)$. Give the four tests
distinct two-element labels on four new elements, using full cubes
at all five larger labels. This yields $5+31+3\cdot20+5\cdot32=256$
rows with counts $128,128,127,127,127$.

\clearpage
\section{Neutral biases and exact ties}\label{sec:neutral}
Assume eligibility throughout this section. In any exact extension
with all singletons tied, toggling them gives a direct product of
$2^S$ with the rows missing $S$. Hence biases outside $S$ are $k$
times the corresponding biases of the latter family. This gives
the necessary condition~\eqref{eq:grid}. In particular $b(P)$ is
neutral by~\eqref{eq:mate} and satisfies~\eqref{eq:grid}.

\subsection{Reversing increments}
For every neutral $z$, with $D$ as above, we have
\begin{equation}\label{eq:scale}
 2^n D z\in\M.
\end{equation}
Indeed the two choices of $B_i$ on a pair give opposite differences
of size $D$ on that pair and zero on the rest of $L$. Combining
these gives $Dz$ on $L$. The preceding construction gives a vector
of $\M$ vanishing on $L$ and strictly negative on $W$.
Add enough copies to put every coordinate of $W$ at or below its
target in $Dz$. Multiply by $2^n$ and fill the remaining deficits
individually using the principal tests of bias $2^{n-1}e_i$.
This works also for $W=\ep$, with no deficits to fill.

As in the proof of Theorem~\ref{thm:nonfc}, the neutral vectors
in $\M$ therefore form a group. In fact for any such $z$ one has
$-z=(2^nD-1)z+2^nD(-z)$. Moreover if an odd multiple of a neutral
$z$ lies in $\M$, then so does $z$ by B\'ezout's identity and
\eqref{eq:scale}, since $2^nD$ is a power of two.

\subsection{Generating the allowed vectors}
For a union-closed $A\subseteq 2^L$ closed under adding each block,
adjoin all subsets of $V$ meeting $W$. Call this operation
\emph{padding}. The resulting test is stable because all internal
rows of $P$ contained in $L$ are unions of blocks. Its bias equals
$b(A)$ on $L$ and is constant on $W$ with value $c=2^m-|A|$,
as seen by counting the rows omitted from the cube. We can also
pad from $L\cup\{w\}$ for $w\in W$. Indeed every row of $P$
contained there lies in $L$, since otherwise deletion of all blocks
would produce $\{w\}$.

For $p>0$ orient every pair and take the product $A$ of the three
states $00,10,11$ on each pair with $2^S$. After padding, the
bias $u$ vanishes on $S$, equals $\pm k3^{p-1}$ on paired endpoints
and equals $c=k(4^p-3^p)$ on $W$. For $p=0$ take the empty family
for $A$, giving $c=k$. In both cases $u$ is neutral and all entries
outside $S$ are odd multiples of $k$.

Reversing one orientation and taking a difference gives
$2k3^{p-1}(e_i-e_j)$ for that pair. Removing the odd factor gives
$2k(e_i-e_j)\in\M$. For $w\in W$, take the product of $A$ with
$2^{\{w\}}$ and pad from $L\cup\{w\}$. Its bias doubles $u$ except
at $w$, where it vanishes. Subtracting this vector from $2u$ gives
$2c e_w$. Removing the odd factor $c/k$ gives $2k e_w\in\M$.

These vectors generate every neutral vector divisible by $2k$.
For a neutral vector satisfying~\eqref{eq:grid}, subtract $u$ if
the quotients are odd and then add it back. Thus every such vector
is in $\M$, including $-b(P)$. Consequently
\[
 \{b(H):H\text{ an exact extension}\}=b(P)+\M=\M.
\]
This proves Theorem~\ref{thm:neutral} and the simultaneous tie
assertion of Theorem~\ref{thm:eligible}. In particular every
attainable vector can be added to any attainable vector.

\paragraph{Example.}
On four marks take $P=\{\ep,1,23,123\}$, again writing strings for sets.
The vector $(0,2,-2,4)$ fails~\eqref{eq:grid} whereas $(0,2,-2,6)$
is attainable. For fresh $x,y$ take $P$, all $R\cup\{4,x\}$
with $R\in P$, and all $R\cup\{4,x,y\}$ with $R\in P\cup\{2,12\}$.
These nested tests give 14 rows with counts $7,8,6,10$.
Four internal rows must omit mark 4, so bias 6 requires at least
ten rows containing it. The construction is therefore smallest.

\clearpage
\section{Which multiples realize every admissible target?}
If a universal multiplier exists, applying it to zero gives
eligibility. Assume eligibility henceforth. By the block decomposition
the inequalities~\eqref{eq:admissible} reduce to one per singleton
and one per pair. We first hold all but one at equality.

\subsection{An obstruction from a single pair}
\begin{lemma}\label{lem:pair}
Fix a pair $T=\{i,j\}$. In an exact extension with zero bias on
every singleton and zero bias sum on each other pair,
\[
 b_i(H)+b_j(H)\in 2kG_r.
\]
\end{lemma}
\begin{proof}
The blocks of $U=L\setminus T$ can all be toggled. Fix the trace
outside $L$, including any new elements, and consider the projections
onto $U$ with state $00$ on $T$, respectively $11$. Denote the two
families by $A,B$. Adding $T$ gives $A\subseteq B$, and by
\eqref{eq:pair} this trace contributes $2(|B|-|A|)$ to the sum.

Each nonempty projection is the product of its block projections.
Indeed one can delete all blocks but one from a row, and unite the
individual choices, since the trace and the state on $T$ stay fixed.
Each singleton has both states. Each pair has $00,11$ and possibly
one or both split states. If $A$ is nonempty, we therefore have
\[
 |A|=k\prod_{\nu=1}^{p-1}a_\nu,\qquad
 |B|=k\prod_{\nu=1}^{p-1}d_\nu,\qquad
 2\le a_\nu\le d_\nu\le4.
\]
For $p=1$ the difference is a multiple of $k$ even if $A$ is empty.
For $p\ge2$, telescope the product difference by replacing factors
one at a time. After dividing by $k$ each term is a nonnegative
integer times a product of $p-2$ factors in $\{2,3,4\}$.
Replace each $4$ by $2$ and double the coefficient. This gives an
element of $G_{p-2}$. If only $B$ is nonempty, absorb one whole
factor into the coefficient before making the same replacements.
Summing over traces proves the result.
\end{proof}

Taking $Me_i$ forces the first row of Theorem~\ref{thm:univ}.
If $p=0$ and $t>0$, take $Me_w$ for $w\in W$.
By~\eqref{eq:grid}, $k\mid M$, and $M/k$ must be even when $t\ge2$.
Finally if $p=t=0$ take $Me_i$ on any singleton. The remaining
$s-1$ singleton blocks are free and hence $2^{s-1}\mid M$.

\subsection{Constructing all the multiples}
Write any admissible $z$ as $z'+z''$, where $z'$ is nonnegative
and supported on $L$. Take $z'_i=z_i$ on singletons and put the
entire sum of each pair on one endpoint of that pair. Then $z''$
is neutral, and $Mz''$ satisfies~\eqref{eq:grid} for every $M$
in the table. Indeed when $2k\nmid M$ there are no pairs and at
most one uncovered mark. By Theorem~\ref{thm:neutral} and additivity
it remains to realize $Me_i$ for $i\in L$.

Suppose $p\ge1$. It suffices to take $M=2kg$ for a generator
$g=2^{r-h}3^h$ of $G_r$. Each construction below first gives a
family on $L$ closed under unions and addition of whole blocks.
Pad it as in Section~\ref{sec:neutral} to get a stable test. We can correct its
bias by any neutral vector satisfying~\eqref{eq:grid}.

\paragraph{One endpoint.}
For $T=\{i,j\}$ and $p\ge2$ choose another pair $R=\{a,b\}$.
On these two pairs take the five rows
\[
 \ep,\quad T,\quad R,\quad T\cup R,\quad T\cup\{a\}.
\]
The first four are balanced, and the last contributes $(1,1,1,-1)$
in order $i,j,a,b$. Take the product with $2^S$ and, on the
remaining $p-2$ pairs, with choices of either $00,11$ or $00,10,11$
so their sizes multiply to $g$. The bias sum on $T$ is $2kg$ and
all other blocks are at equality. For $p=1$ simply require $T$
present and use $2^S$, giving sum $2k$. In either case singleton
biases vanish in the padded test. Toggling those singletons shows
that its bias satisfies~\eqref{eq:grid}, as does $Me_i$.
Their difference is therefore an available neutral correction.

\paragraph{One singleton.}
For $i\in S$ and $p\ge2$ require $i$ present, leave other singletons
free, take $00,11$ on two pairs, and take the choices giving $g$
on the rest. The size is $2^{s-1}\cdot4g=M$.
This gives bias $M$ at $i$. The only other nonzero biases on $L$
are $\pm M/3$ on the three-state pairs, multiples of $2k$ since
then $3\mid g$. On $W$ the bias is $2^{|L|}-M$, also divisible
by $2k$. For $p=1$ use a two-state pair and take two copies of
the padded test, giving $M=2k$ at $i$ and a multiple of $2k$
on $W$. The difference from $Me_i$ is again an available correction.

When $p=0$ and $i\in S$, pad the subsets of $S$ containing $i$.
This gives $2^{s-1}$ at $i$ and on every mark in $W$, zero elsewhere.
Take $M/2^{s-1}$ copies and cancel the resulting uncovered biases
using~\eqref{eq:grid}. This proves sufficiency in all cases.

The minima follow directly, since $2^r$ is the smallest positive
element of $G_r$. Each listed minimum divides $2^{n-1}$ and every
positive multiple of a universal multiplier works by scaling $z$.
For sharpness take $P=2^{V\setminus\{i\}}$. It witnesses its own
eligibility and has $s=n-1$, $p=0$, $t=1$. This completes
Theorem~\ref{thm:univ}.

\subsection{The last gap}
The Frobenius number of a geometric progression is
classical~\cite{kop,ong,tripathi}. For clarity we give the short
calculation here. Put $g_j=2^{r-j}3^j$. The relation $2g_j=3g_{j-1}$
reduces the coefficients of $g_r,\ldots,g_1$ successively to
$\{0,1\}$. Parity determines the coefficient of $g_r$. Subtract
that term and divide by two to obtain the same problem for $r-1$.
The $2^r$ choices therefore give distinct residues modulo $2^r$.
Setting the coefficient of $g_0$ to zero gives the smallest
representative in $G_r$ of each residue. For $r\ge1$ the largest
missing nonnegative integer is
\[
 \sum_{j=1}^{r}2^{r-j}3^j-2^r=3^{r+1}-4\cdot 2^r.
\]
For $r=0$ there are no gaps. In particular with four pairs and no
singletons the last missing even multiplier is $2\cdot11=22$.

\subsection{Explicit witnesses on four pairs}
For the family of all unions of four pairs, consider the three
generators $8,12,18$ for the universal multipliers. We construct
extensions attaining these biases on one endpoint $i$ of a pair $T$,
while tying all other marks. The construction makes the roles of the
two factors 2 and 3 explicit.

On the three remaining pairs form products $A\subseteq B$. On the
first pair take $00,11$ in $A$ and $00,10,11$ in $B$. On each of
the remaining two pairs choose either of these state sets, using
the same choice in $A$ and $B$. If the last two sizes have product
$g$, then $|A|=2g$ and $|B|=3g$. Use $A$ when $i$ is absent and
$B$ when $i$ is present, independently of the other endpoint of $T$.
This is a stable test since $A\subseteq B$ and each product permits
adding whole blocks. Its bias on $i$ is $2(|B|-|A|)=2g$, with zero
bias on its partner. On the other pairs its biases are $2b(A)+2b(B)$.

Exchange the endpoints of every pair in $A$ and $B$. This negates
each bias because every pair sum is zero. Use each exchanged family
as a separate test with $00,11$ on $T$, omitting the test from $A$
when $g=4$ since $A$ is then balanced. The two or three tests
together give precisely $2g e_i$. Place them at the distinct labels
of size $h-1$ on $h$ new elements, where $h$ is the number of tests.
Only the largest label needs a full cube. Including the 16 original
rows gives the following counts.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$g$ & Bias on $i$ & New elements & Rows & Count on $i$\\
\midrule
4 & 8 & 2 & 336 & 172\\
6 & 12 & 3 & 392 & 202\\
9 & 18 & 3 & 452 & 235\\
\bottomrule
\end{tabular}
\end{center}
The full cube accounts for 256 rows in each example. For the first
target, the construction in the next section reduces the total to
144 rows while still using just two new elements.

\clearpage
\section{A sharp ninefold bound}
We prove Theorem~\ref{thm:nine}. Write $T=\{i,j\}$ for the
distinguished pair and call all other blocks auxiliary.
Put $d=s+p-1$. The family of all unions of the blocks is itself
balanced. By Lemma~\ref{lem:pair} the least positive bias on $i$
alone is at least $2^d$, and Theorem~\ref{thm:univ} attains it.
We now minimize the size of an extension with bias $2^d e_i$.

\subsection{Construction}
Select another pair $R=\{a,b\}$ in either order. Choose any two
incomparable sets $Y,Z$ of new elements. Let $D$ denote the
intersection with $T$. On these four marks and the new elements
use exactly the rows of Table~\ref{tab:sharp}. On each remaining
block independently take either the empty or the full block.

\begin{table}[ht]
\centering
\begin{tabular}{llll}
\toprule
Outside trace & Allowed $D$ & Allowed part in $R$ & Rows\\
\midrule
$\ep$ & $\ep,T$ & $\ep,R$ & 4\\
$Y$ & $\ep,T$ & $\ep,\{b\},R$ & 6\\
$Z$ & all four & $\ep,R$, also $\{a\}$ if $i\in D$ & 10\\
$Y\cup Z$ & all four & all four & 16\\
\bottomrule
\end{tabular}
\caption{All cases of equality, before taking the product with the
remaining $d-1$ blocks. Each trace specifies one group of rows.}
\label{tab:sharp}
\end{table}

Each group is union-closed and stable under adding whole pairs.
Unions between the two intermediate traces land in the full top
group. The 36 rows have counts $19,18,18,18$ on $i,j,a,b$.
The remaining $d-1$ blocks multiply these counts and the number of
rows by $2^{d-1}$ while tying every remaining mark. This gives
$36\cdot2^{d-1}=9|P|$ rows. Distinct singleton traces $Y,Z$
use just two new elements. In general an element in $Y\setminus Z$,
$Z\setminus Y$ or $Y\cap Z$ has frequency $22/36$, $26/36$ or
$32/36$, respectively. For four pairs and no singletons the
two-element construction has 144 rows with counts
$76,72,72,72,72,72,72,72,104,88$ in a suitable order.

\subsection{Removing auxiliary factors}
Consider any exact extension of the required bias. Every auxiliary
block can be toggled by equality. If no row splits such a block $U$,
then $H$ factors as a product with $\{\ep,U\}$. Remove this factor.
The size and all remaining biases halve, the remaining internal rows
are still exactly the unions of blocks, and all used new elements
remain in use. This reduces $d$ by one. We cannot reach $d=0$
since biases 1 and 0 would have different parities.

We may therefore assume all $d$ auxiliary blocks are pairs, each
split somewhere. Both orientations occur by equality of the endpoint
counts. Let $n_{00},n_{10},n_{01},n_{11}$ count states on $T$.
The biases give
\[
 n_{11}-n_{00}=n_{10}-n_{01}=D_0,\qquad D_0=2^{d-1}.
\]
A split $10$ occurs. Toggling every auxiliary block gives at least
$2^d$ rows in that state, so $01$ occurs too. Splits have nonempty
outside traces by exactness. Write $\Omega=(\bigcup H)\setminus V$
for the used new elements.

Suppose $d\ge2$. With outside trace $\Omega$ and $T$ full, every
assignment on the auxiliary pairs occurs. Indeed start with the
union of all rows and delete every auxiliary pair. Unite this row
with a witness for a desired split, delete the other auxiliary
blocks and combine the individual choices by union.

Fixing any state of one auxiliary pair now leaves $4^{d-1}>D_0$
such rows. Globally only $D_0$ rows with $T$ full lack partners
missing $T$, by the injection adding $T$. Thus each fixed state also
occurs at $\Omega$ with $T$ absent. Deleting the other blocks and
combining the choices again gives every assignment at $\Omega$ with
$T$ absent. Uniting the empty auxiliary assignment there with the
two split witnesses on $T$, deleting auxiliary blocks and combining
with the preceding rows fills both split states. The top trace is
therefore a full cube.

Together with the internal rows this gives
\[
 |H|\ge4^{d+1}+2^{d+1}\ge18\cdot 2^d.
\]
Equality would leave only two traces, each balanced, which cannot
give the required positive bias. The same observation rules out
one new element regardless of the row count in this case.

\subsection{The four remaining marks}
Now $d=1$, with auxiliary pair $R=\{a,b\}$. Project away $R$,
keeping track of its state. The states $\ep,R$ give the same
projection $K$ by toggling. The states $\{a\},\{b\}$ give projections
$A,B\subseteq K$ with $|A|=|B|=m$ by equal endpoint counts.
Both are stable under union with $K$ by using its representatives
missing $R$. Neither has a row contained in $T$. We have
\begin{equation}\label{eq:slices}
 |H|=2(|K|+m),\qquad b_l(H)=2b_l(K)+b_l(A)+b_l(B)\quad(l=i,j).
\end{equation}
Every projection permits addition of $T$ and hence has even
nonnegative bias sum on $T$. The weighted total of the sums is 2.
After interchanging $a,b$ if necessary, $K,B$ have sum zero and
permit toggling $T$, while $A$ has sum 2.

Let $F=\{\Omega\cup X:X\subseteq T\}$. Toggling $T$ at the largest
row of $K$ and using both split witnesses gives $F\subseteq K$.
Since $B$ is nonempty, it contains a row missing $T$ by toggling.
Stability then gives $F\subseteq B$. If $A$ had no row missing $T$,
its bias sum would allow only one row containing $T$. Adding $T$
would map every row of $A$ to that one row, so $m\le3$, impossible.
Thus $F\subseteq A$ too.

The two sets $A,B$ have equal size and different bias sums.
Consequently $B\setminus F$ is nonempty, and toggling $T$ there
gives $m\ge6$. Put
\[
 E=\{\ep,T\},\qquad N=(K\setminus B)\setminus E.
\]
Exactness gives $E\subseteq K\setminus B$ and every row of $N$
has nonempty outside trace. For $X\in K\setminus B$, its deletion
$X\setminus T$ cannot lie in $B$, since union with $X$ would put
$X$ in $B$. Nor can $X\cup T$ lie in $B$ by toggling there.
Thus $N$ permits toggling $T$. Choosing $X\in A\setminus B$
gives two distinct rows in $N$ and $|K|\ge m+4$.
For $m\ge7$ this gives $|H|\ge36$.

If $m=6$, the two rows of $B\setminus F$ differ by the whole of $T$,
so $b_j(B)=0$. In $A\setminus F$ the two rows must be a split $X$
and $X\cup T$, since the excess of full over absent is one and
addition is allowed. Then $X\notin B$, and $N$ contains
$X\setminus T,X,X\cup T$. If these were all of $N$, we would have
\[
 b_j(K)=b_j(N)=b_j(A)-1,\qquad
 0=2b_j(K)+b_j(A)=3b_j(A)-2,
\]
impossible over the integers. Thus $|N|\ge4$, $|K|\ge12$, and again
$|H|\ge36$. One new element would allow at most $2^5=32$ rows.
Restoring removed factors proves both lower bounds.

\subsection{Equality}
Exactly one auxiliary pair splits by the strict inequality for
$d\ge2$. In the reduced system $|K|+m=18$, so $m=6$ or $7$.
If $m=7$, then $N$ consists of the binary pair obtained by toggling
$T$ on a row of $A\setminus B$. Hence $b_j(K)=b_j(B)$, giving
$b_j(A)=-3b_j(B)$ by~\eqref{eq:slices}. But $K\setminus A$ has
size four and contains $E$, so $|b_j(K)-b_j(A)|\le2$. This is
impossible since $b_j(B)$ is odd.

It follows that $m=6$, $|K|=12$, $|N|=4$. Three known rows of $N$
have outside trace $Z=X\setminus T$. Any other trace would cost
at least two further rows by toggling. Thus $N$ is full over $Z$,
so $b_j(K)=0$ and~\eqref{eq:slices} gives $b_j(A)=0$.
Hence $X=Z\cup\{i\}$.

Write $Y$ for the common outside trace of the two rows in
$B\setminus F$. Uniting $Y\in B$ with $Z\cup T\in A$ gives a row
in $A\cap B$ by both stability conditions. This intersection is
exactly $F$ since $A\setminus F\subseteq N$. Thus $Y\cup Z=\Omega$.
Both traces are proper subsets of $\Omega$, so they are incomparable.
Reassembling $K,A,B$ gives precisely Table~\ref{tab:sharp}. This
completes Theorem~\ref{thm:nine}.

\clearpage
\subsection{What one new element permits}
There is a related exact description if the bias on $i$ can be
larger. Let $P$ again be all unions of $s$ singletons and $p$ pairs,
now allowing $p=1$.

\begin{proposition}\label{prop:one}
With exactly one new element, a positive bias $Me_i$ at an endpoint
of $T$ is attainable if and only if
\[
 \frac{M}{2^{s+p}}\in
 \{2^u:0\le u\le p-1\}\ \cup\
 \{2^u-2^v:0\le v<u\le p-1\},
\]
where $u,v$ are integers.
\end{proposition}
\begin{proof}
Among rows containing the new element, take the four projections
onto the auxiliary blocks for the four states of $T$.
Write $A$ for state $00$ and $B$ for $11$. Each projection lies
in $B$ by adding $T$. Each nonempty projection is a product of
block choices by the proof of Lemma~\ref{lem:pair}. It also contains
$A$, since it has a row missing all auxiliary blocks, which can be
united with any representative from $A$.

If $B$ allowed only one orientation of a split on an auxiliary
pair, the opposite orientation could never occur, violating equal
counts there. If $A$ allowed only one, every nonempty projection
would permit that orientation. By the product form its imbalance
would either have that sign or vanish, and the imbalance from $A$
would be strict. This too is impossible. Thus $B$ has size
$2^{s+p-1}2^u$ for some $u$, and $A$ is empty or has size
$2^{s+p-1}2^v$. Since $M=2(|B|-|A|)$, the list follows.

Conversely use all singleton choices and allow both splits on $u$
auxiliary pairs in $B$, with only whole blocks on the others.
Take $A$ empty or of the same form with only $v$ of those pairs
allowing splits. Use $B$ for both states containing $i$ and $A$
for the other two. This group of rows is closed under union and
adding internal blocks. Mark $j$ is free, all auxiliary marks tie,
and $i$ has bias $2(|B|-|A|)$.
\end{proof}

\section{Verification and provenance}
All repository links point to the \tree{} at revision
\href{https://github.com/shenhuang343/frankl/commit/\rev}{\texttt{782435c10c801c82}}.
The \src{fc/verification.md}{verification guide} gives additional
commands and links to the underlying notes.

\paragraph{Formal statements.}
The Lean 4 equivalences permitting an arbitrary finite number of
new elements use an infinite ambient type. All rows and families
are finite. For \src{fc/bias.md}{common parity} the equivalence is in
\sid{ExactBias}, the construction on a specified ground in
\sid{ExactCounts}, and the quadratic bounds in \sid{NearColumns}.
The \src{fc/atoms.md}{atom estimate} and bounded pattern criterion
are in \sid{AtomTransfer} and \sid{PatternCriterion}.
The \src{fc/neutral.md}{neutral vectors} and
\src{fc/multipliers.md}{universal multipliers} are treated in
\sid{NeutralCriterion}, \sid{UniversalCriterion} and
\sid{UniversalSharp}.

For the \src{fc/ninefold.md}{ninefold theorem},
\sid{MinimumRows} and \sid{FreshMinimum} give the lower bounds
and a simultaneous construction with two fresh labels.
In \sid{RayRigidity}, \texttt{System.equality} gives the unique
split auxiliary pair, the 36-row restriction and the three
projections in the form \texttt{TwoTraces}. Interpreting these
as Table~\ref{tab:sharp}, checking arbitrary incomparable labels
and their frequencies, and Proposition~\ref{prop:one} are arguments
in this paper outside those Lean statements.

\clearpage
\paragraph{Reproduction.}
The \src{fc/check_atoms.py}{eligibility check} tests all 5,100
union-closed families on one through four labelled marks. The
\src{fc/bias_cases.py}{bias check} tests 11,212 common-parity
targets on the 40 non-FC inputs in this range.
The \src{fc/check_multipliers.py}{product checks},
\src{fc/multiplier_examples.py}{explicit families} and
\src{fc/check_ninefold.py}{equality examples} are also independent
of the proofs. From the repository root, use the pinned Lean
toolchain and Python 3.10 or later in Bash.
\begin{verbatim}
(cd formal && lake exe cache get && lake build Frankl.ExactBias \
    Frankl.NearColumns Frankl.PatternCriterion Frankl.NeutralCriterion \
    Frankl.UniversalSharp Frankl.FreshMinimum Frankl.RayRigidity)
set -eo pipefail
for f in check_atoms bias_cases check_multipliers multiplier_examples \
         check_ninefold
do
  python3 -IBS "fc/$f.py" | diff -u "fc/$f.txt" -
done
\end{verbatim}

\paragraph{AI disclosure.}
OpenAI Codex developed the arguments and generated most of the
exposition, formal proofs and computational checks in this project.
Shenhao Huang has only a partial understanding of the arguments.
The preprint has had no independent human peer review.

\end{document}